\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,hmargin=30mm,vmargin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,microtype,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\AtBeginDocument{%
  \begingroup
    \normalfont\normalsize
    \global\normalparindent=4\fontdimen2
  \endgroup
  \parindent=\normalparindent
  \listparindent=\normalparindent
}
\setlist{listparindent=\normalparindent}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em}
\setlist[itemize]{leftmargin=1.8em}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}.}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}

\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Int}{int}
\makeatletter
\@ifundefined{subjclassname@2020}
  {\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}}{}
\AtBeginDocument{{\small\check@mathfonts}}
\makeatother

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diver}{div}
\newcommand{\op}{\mathrm{op}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Z}{\mathbb Z}
\newcommand{\trans}{\mathsf T}
\newcommand{\Kcal}{\mathcal K}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\diff}{\mathrm d}

\hypersetup{pdfsubject={Differential geometry of complete surfaces in Euclidean three-space},
  pdfkeywords={Milnor conjecture, principal curvatures, saddle surface, entire graph},
  pdftitle={A counterexample to Milnor's conjecture on the principal curvatures of a complete surface},
  pdfauthor={Xueyuan Wan}}
\title[Milnor's conjecture on principal curvatures]
{A counterexample to Milnor's conjecture on the principal curvatures of a complete surface}
\author{Xueyuan Wan}
\address{Xueyuan Wan: Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing 400054, China}
\email{xwan@cqut.edu.cn}
\date{December 14, 2026}

\begin{document}
\begin{abstract}
In this paper, we give a counterexample to a conjecture of John
Milnor on the principal curvatures of a complete surface in Euclidean
three-space. We construct a smooth entire graph of negative Gauss
curvature on which the sum of the squares of the principal curvatures
is everywhere greater than two. In particular, the two principal
curvatures cannot tend to zero along the same sequence of points.
The graph can be chosen arbitrarily close in $C^1$ to $z=xy$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:introduction}

Let $S$ be a connected surface without boundary immersed in $\R^3$.
For a given local unit normal $\nu$, the principal curvatures $k_1$
and $k_2$ are the eigenvalues of the shape operator $A=-\diff\nu$.
Denote by $K$, $H$ and $|A|^2$ the Gauss curvature, the mean
curvature and the squared norm of the second fundamental form,
respectively. Then
\[
 K=k_1k_2,\qquad H=\tfrac12(k_1+k_2),\qquad |A|^2=k_1^2+k_2^2.
\]
A point is called an \emph{umbilic} if $k_1=k_2$. Here and below,
completeness is understood with respect to the induced metric.

By a theorem of Hilbert \cite{Hil01}, there is no complete regular
surface of constant negative Gauss curvature in $\R^3$. Later,
Efimov \cite{Efi64} proved that a complete $C^2$ immersion of a
surface in $\R^3$ cannot satisfy $K\leq -c$ for any constant
$c>0$. In particular, if a complete surface satisfies $K<0$, then
$|k_1k_2|=|K|$ tends to zero along some sequence of points. It is
natural to ask whether one can choose the sequence so that
\emph{both} $|k_1|$ and $|k_2|$ tend to zero.

An affirmative answer would follow from a conjecture of John
Milnor stated by Klotz and Osserman in
\cite[pp.~313, 316--317]{KO66}. We use the $C^2$ formulation of
T.~Klotz Milnor \cite[Introduction]{Mil72} and Alexandrov
\cite[Conjecture~4]{Ale21}.

\begin{conjecture}[John Milnor, {\cite[\S4]{KO66}}]\label{conj:milnor}
Let $S$ be a complete $C^2$ immersed surface in $\R^3$.
Suppose that $S$ has no umbilics and that $\inf_S(k_1^2+k_2^2)>0$.
Then $K$ either takes both positive and negative values or vanishes
identically.
\end{conjecture}

We shall show that the conjecture fails even for an entire graph,
i.e., a graph over all of $\R^2$. For $x=(x_1,x_2)\in\R^2$, set
$f_0(x)=x_1x_2$. Denote by $Df$ the gradient of $f$, written as
a column vector, and by $\Sigma_f$ the graph of $f$.

\begin{theorem}\label{thm:main}
For every $\delta>0$, there is a function $f\in C^\infty(\R^2)$ such that
\begin{equation}\label{eq:closeness}
 \sup_{x\in\R^2}\bigl(|f(x)-f_0(x)|+|Df(x)-Df_0(x)|\bigr)<\delta .
\end{equation}
The graph $\Sigma_f$ is a complete embedded plane. With respect to the
upward unit normal, its principal curvatures $\lambda$ and $-\mu$ satisfy
\begin{equation}\label{eq:gap}
 \lambda>0,\qquad \mu>0,\qquad 2<\lambda+\mu<4
 \qquad\text{on }\R^2 .
\end{equation}
Its Gauss map is a diffeomorphism onto the open upper hemisphere, and
its total absolute curvature is $2\pi$.
\end{theorem}

Indeed, it follows from \eqref{eq:gap} that
\begin{equation}\label{eq:violation}
 K=-\lambda\mu<0,\qquad
 |A|^2=\lambda^2+\mu^2\geq\tfrac12(\lambda+\mu)^2>2 .
\end{equation}
Thus the surface has no umbilics and the conclusion of the
conjecture fails. Here the Gauss map assigns to any point of
$\Sigma_f$ its upward unit normal, and the total absolute curvature
is $\int_{\Sigma_f}|K|\dd A$, where $\dd A$ is the area element.

\subsection{The two principal curvatures}
Let $S$ be an oriented surface with $K<0$. As above, denote the
positive and negative principal curvatures by $\lambda$ and $-\mu$,
respectively. If $S$ is complete, then by the principal curvature
theorem of Smyth and Xavier \cite[p.~444, part~(i)]{SX87}, one has
\begin{equation}\label{eq:separate}
                 \inf_S\lambda=\inf_S\mu=0 .
\end{equation}
As pointed out by Smyth and Xavier on p.~449, the question is
whether $\lambda$ and $\mu$ approach the two infima in
\eqref{eq:separate} along a common sequence of points of $S$.
Consider the curvature diagram of Klotz and Osserman
\cite[p.~317]{KO66}, i.e., the set of points $(\lambda(x),-\mu(x))$
for $x\in S$. The question is equivalent to asking whether the
origin belongs to the closure of this set. For our graph the
diagram comes arbitrarily close to each coordinate axis and stays
a positive distance from the origin.

The same question can be formulated in terms of $H^2-K$ (see
Yau \cite[Problem~62]{Yau82}, Smyth and Xavier \cite[p.~449]{SX87}
and Barreto and Fontenele \cite[p.~1438]{BF23}). In fact, for
$K<0$, one has
\[
 \tfrac14|A|^2\ \leq\ H^2-K
       =\tfrac14(\lambda+\mu)^2\ \leq\ \tfrac12|A|^2.
\]
Hence $\inf_S(H^2-K)=0$ if and only if $\inf_S|A|=0$. For our
graph we have $H^2-K>1$ at every point.

Toponogov distinguished $\inf_S\lambda+\inf_S\mu$ from
$\inf_S(\lambda+\mu)$ in his discussion of complete surfaces with
$K\leq0$ \cite[Problem~2.6.10 and the paragraph following its solution,
p.~113]{Top06}.

Suppose that one fixed principal curvature of such a surface is
bounded away from zero in absolute value. Passing to the orientable
double cover if necessary, we may choose the normal so that this
principal curvature is positive. Since $K\leq0$, the other one is
nonpositive. If $K$ were negative at some point, there would be
principal curvatures of both signs. By the principal curvature
theorem the infimum of the positive ones would be zero, a
contradiction. Hence $K\equiv0$. By the cylinder theorem of
Hartman and Nirenberg \cite[Theorem~III]{HN59}, the surface is a
generalized cylinder, i.e., it is obtained by translating a plane
curve along a line perpendicular to its plane. See also
\cite[Theorem~1]{GMT14}, \cite[p.~1059]{GMT15} and
\cite[\S3]{CFGMS21}. An example of such a cylinder with variable
nonzero principal curvature was given by Ni, Zhang and Zhang
\cite[Proposition~8.1]{NZZ26}. It satisfies the second alternative
of Conjecture~\ref{conj:milnor}.

For $\Sigma_f$, the points at which $\lambda$ is small and those
at which $\mu$ is small can have projections arbitrarily close to
one another. More precisely, denote by $B_r(z)$ the open disk with
center $z$ and radius $r$ in the base plane. In
Section~\ref{sec:infinity} we shall prove that for any $r>0$,
\begin{equation}\label{eq:localclaim}
 \inf_{B_r(z)}\lambda+\inf_{B_r(z)}\mu
 \leq \frac{C_{r,\delta}}{|z|^4}
 \qquad\text{for all sufficiently large }|z| .
\end{equation}
Here $C_{r,\delta}$ depends only on $r$ and $\delta$. Since
$\lambda+\mu>2$, it follows that $H$ changes sign over each such
disk. At any point where $H=0$, we have $\lambda=\mu>1$ and hence
$K<-1$. Note also that strict separation in the sense of
\cite[(2.2)]{GMT15} would mean that there exist constants $a<b$
such that $-\mu\leq a<b\leq\lambda$ everywhere. This is impossible
by \eqref{eq:separate}.

\subsection{Some related results}
For surfaces of nonzero constant mean curvature the conjecture was
proved by Klotz and Osserman \cite[Propositions~1 and~2]{KO66}.
When $H=0$, one has $|A|^2=-2K$ and the assertion follows from
Efimov's theorem. T.~Klotz Milnor discussed the conjecture further
in \cite{Mil72,Mil74}. Bleecker \cite[p.~131]{Ble78} proved that a
$C^4$ immersion satisfying the hypotheses of the conjecture has
zero total curvature if $K$ is locally constant outside a compact
set. In the case $K>0$, Fontenele and Xavier \cite{FX19} proved
the existence of an umbilic on $S$ under the assumptions that
$\inf_S|A|>0$ and the covariant derivative of $A$ is bounded.

For an entire graph whose mean curvature $H$ does not change sign,
one has $\inf |A|=0$. This was proved by Hasanis and Vlachos
\cite{HV04} for bounded $|A|$ and by Fontenele and Silva
\cite{FS05} in the general case. For a graph over a closed disk of
radius $r$ in $\R^2$, Fontenele
\cite[Theorem~1.7 and Corollary~1.8]{Fon10} obtained the estimate
$\inf |A|<2/r$ if $H$ does not change sign. Applying this estimate
to our graph and using \eqref{eq:violation}, we see that $H$
changes sign over every disk of radius $\sqrt{2}$. By
\eqref{eq:localclaim} the same holds for any given radius $r>0$
provided the center is sufficiently far from the origin.

For an entire graph of dimension $n\geq3$ in $\R^{n+1}$ with
negative Ricci curvature, one has $\inf |A|=0$
\cite[Corollary~1.6]{Fon10} (see also
\cite[Theorem~1.3 and Corollary~1.4]{BF23}). In dimension two
the Ricci tensor is $K$ times the metric. Thus
Theorem~\ref{thm:main} shows that the assumption $n\geq3$ cannot
be omitted.

\subsection{Idea of the proof}
Consider the hyperbolic paraboloid $z=f_0(x)=x_1x_2$. Its Gauss
curvature is negative and both principal curvatures tend to zero
at infinity. We shall perturb $f_0$ so that the function and its
first derivatives change very little, while the sum of $\lambda$
and $\mu$ becomes greater than two. The difficulty is to keep
both of them positive.

For this purpose we introduce a function $t$ with $0<t\leq1$ and
consider the inequality
\begin{equation}\label{eq:introcondition}
                     (\lambda+t)(\mu+t)>4t .
\end{equation}
At any given point of the paraboloid we can take $t$ sufficiently
small so that the inequality holds. For $t=1$, by the
arithmetic--geometric mean inequality, we get $\lambda+\mu>2$.
We shall increase $t$ to $1$ successively on larger and larger
disks.

Fix $t$ at a point. There are two directions in which a rank-one
variation of the shape operator leaves the left-hand side of
\eqref{eq:introcondition} unchanged to first order. If we use a
periodic function of one variable in one of these directions, the
second-order term vanishes wherever the second derivative of the
function vanishes. If we use both directions, the product of the
two second derivatives occurs with a negative coefficient. In
Section~\ref{sec:algebra} we shall see that by adding a mixed
second derivative we can make the second-order term positive for
\emph{every} pair of values of the two phases.

Small oscillatory perturbations were used by Nash \cite{Nas54}
and Kuiper \cite{Kui55} in the construction of isometric immersions
and by Gromov in the method of convex integration \cite{Gro86}.
For an application to the very weak Monge--Amp\`ere equation, see
Lewicka and Pakzad \cite[Proposition~3.1]{LP17}.

In our case the two oscillations occur in the Hessian of one
smooth function. The lengths of the gradients of the two phases
may be quite different. We choose the frequencies so that the
number of perturbations needed on a given disk can be estimated
independently of these lengths (see Sections~\ref{sec:phases}
and~\ref{sec:step}). By taking the supports of the subsequent
perturbations outside successively larger disks, we leave any
given compact part of the graph unchanged after finitely many
steps.

\section{A calculation with the shape operator}\label{sec:algebra}

\subsection{The shape operator of a graph}
Let $f$ be a smooth function on an open subset of $\R^2$ and
denote by $e_1,e_2$ the standard basis of $\R^2$. The coordinate
vector fields corresponding to $x_1,x_2$ on the graph of $f$ are
$X_i=(e_i,\partial_i f)$. Set
\[
 w=(1+|Df|^2)^{1/2},\qquad g=I+Df\,Df^{\trans},\qquad
 \nu=\frac{(-Df,1)}{w}.
\]
Here $I$ is the identity matrix, the superscript $\trans$ denotes
the transpose and $\nu$ is the upward unit normal. The matrix
of the first fundamental form is $g$, since
$\langle X_i,X_j\rangle=g_{ij}$. The second fundamental form
has matrix $D^2f/w$, as
$\langle\partial_iX_j,\nu\rangle=\partial_i\partial_j f/w$.
Thus in the orthonormal frame $(X_1,X_2)g^{-1/2}$, the shape
operator is given by
\begin{equation}\label{eq:shape}
 A(f)=M D^2f M,\qquad
 M=M(Df)=w^{-1/2}g^{-1/2}.
\end{equation}
For the positive inverse square root of $g$ we have
\[
 g^{-1/2}=I-\frac{Df\,Df^{\trans}}{w(w+1)}.
\]
In fact, the matrix on the right is the identity on the orthogonal
complement of $Df$ and maps $Df$ to $Df/w$. For $Df=0$ it is
just $I$. Hence $M$ depends smoothly on $Df$ and one has
\[
 \det M=w^{-2},\qquad \|M\|_{\op}=w^{-1/2},
\]
where $\|\cdot\|_{\op}$ is the operator norm for the Euclidean
metric. By taking the determinant and the trace in
\eqref{eq:shape}, we get
\begin{equation}\label{eq:dettrace}
 \det A(f)=\frac{\det D^2 f}{w^4},\qquad
 \tr A(f)=\frac{\tr D^2 f}{w}
       -\frac{(Df)^{\trans}D^2f\,Df}{w^3}
       =\diver\left(\frac{Df}{w}\right).
\end{equation}
Here we have used $g^{-1}=I-w^{-2}Df\,Df^{\trans}$ in computing
the trace and $Dw=D^2f\,Df/w$ in the last equality.

\subsection{An auxiliary inequality}
For any real symmetric $2\times2$ matrix $A$, denote the difference
of its largest and smallest eigenvalues by
\[
 G(A)=\sqrt{(A_{11}-A_{22})^2+4A_{12}^2}.
\]
If $\det A<0$, we denote the eigenvalues of $A$ by $\lambda$ and
$-\mu$, where $\lambda,\mu>0$. In this case $G=G(A)=\lambda+\mu$.
For $0<t\leq1$, set
\begin{equation}\label{eq:B}
 B(A,t)=-\det A+t(G(A)-4+t)=(\lambda+t)(\mu+t)-4t.
\end{equation}
In varying the graph and the parameter we shall keep the inequalities
\begin{equation}\label{eq:open}
             \det A<0,\qquad G(A)<4,\qquad B(A,t)>0 .
\end{equation}
For $t=1$, by the arithmetic--geometric mean inequality we have
\[
          4<(\lambda+1)(\mu+1)\leq(1+G/2)^2,
\]
which gives the lower bound in \eqref{eq:gap}.

Let us see where we need to change the shape operator in order to
increase the parameter. From \eqref{eq:open}, if $G\leq4-3t/2$,
we have
\begin{equation}\label{eq:smallgap}
             \lambda\mu>t(4-t-G)\geq t^2/2.
\end{equation}
Thus a small change of $A$ preserves the signs of the eigenvalues.
On the other hand, for $G\geq4-7t/4$, one has
\begin{equation}\label{eq:largegap}
             \partial_t B(A,t)=G-4+2t\geq t/4.
\end{equation}
So in this case we can increase $t$ with $A$ fixed. We shall use
the overlap of the two ranges in choosing a cutoff function.

\subsection{Two rank-one variations}
Fix $A$ and $t$ satisfying \eqref{eq:open}. Take an orthonormal
basis of eigenvectors of $A$ so that $A=\operatorname{diag}(\lambda,-\mu)$.
For any symmetric matrix $E$, denote by $L(E)$ the differential
of $B$ with respect to $A$ applied to $E$. For $u$ near zero,
we have
\begin{align*}
 -\det(A+uE)&=\lambda\mu+u(\mu E_{11}-\lambda E_{22})-u^2\det E,\\
 G(A+uE)&=\sqrt{\bigl(G+u(E_{11}-E_{22})\bigr)^2+4u^2 E_{12}^2}\\
        &=G+u(E_{11}-E_{22})+\frac{2u^2}{G}E_{12}^2+O(u^3).
\end{align*}
Taking the terms of first order in $u$, we obtain
\begin{equation}\label{eq:first}
            L(E)=(\mu+t)E_{11}-(\lambda+t)E_{22}.
\end{equation}
For $v\ne 0$, the matrix $vv^{\trans}$ belongs to the kernel of
$L$ if and only if $(\mu+t)v_1^2=(\lambda+t)v_2^2$. To write
down unit vectors in these two directions, set
\begin{equation}\label{eq:directions}
 p=\frac{\lambda+t}{G+2t},\quad q=\frac{\mu+t}{G+2t},\qquad
 v_\pm=\begin{pmatrix}\sqrt p\\ \pm\sqrt q\end{pmatrix},\qquad
 P_\pm=v_\pm v_\pm^{\trans}.
\end{equation}
Note that $p+q=1$, so that $v_\pm$ are unit vectors. Set
\[
 C=v_+v_-^{\trans}+v_-v_+^{\trans}
   =2\begin{pmatrix}p&0\\0&-q\end{pmatrix}.
\]
Applying \eqref{eq:first} to $P_+$, $P_-$ and $C$, we get
\begin{equation}\label{eq:mixed}
 L(P_+)=L(P_-)=0,\qquad
 \ell:=L(C)=\frac{4(\lambda+t)(\mu+t)}{G+2t}>0 .
\end{equation}
Since $\ell>0$, we can prescribe the contribution of the mixed
second derivative.

For any two real numbers $a$ and $b$, set
\begin{equation}\label{eq:S}
 S=aP_++bP_-=
 \begin{pmatrix}
     p(a+b)&\sqrt{pq}(a-b)\\
     \sqrt{pq}(a-b)&q(a+b)
 \end{pmatrix}.
\end{equation}
By a direct calculation, $\det S=4pq\,ab$. Hence the coefficient
of $u^2$ in the expansion of $B(A+uS,t)$ is
\begin{equation}\label{eq:W}
 W(a,b)=-4pq\,ab+\eta(a-b)^2,\qquad
 \eta=\frac{2tpq}{G}>0.
\end{equation}
For instance, $W(a,0)=\eta a^2$, whereas $W(a,a)=-4pq\,a^2$.
Thus $W$ need not be positive. If we add $u^2 R$ to $A+uS$,
the coefficient of $u^2$ becomes $W(a,b)+L(R)$.

\subsection{Choosing the second-order term}
Let $a=a(s)$ and $b=b(r)$ be two smooth periodic functions of
$s$ and $r$, respectively, both of mean zero and mean square $1/2$.
We want to choose the second-order term so that
$W(a,b)+L(R)$ is positive. In our construction $L(R)$ will be
the mixed second derivative of a function periodic in both variables.
Integrating with respect to $s$ over a period, we get zero for
any fixed $r$. The same holds on integrating with respect to $r$
for any fixed $s$.
It suffices therefore to find a positive function having the same
average as $W$ in each variable and to realize the difference as
such a mixed derivative.

Denote by angle brackets the average with respect to the variables
indicated by the subscript. From \eqref{eq:W}, one has
\[
 \langle W\rangle_r=\eta(a^2+1/2),\qquad
 \langle W\rangle_s=\eta(b^2+1/2),\qquad
 \langle W\rangle_{s,r}=\eta .
\]
Since the first two averages depend on different variables, we
can take their product and divide it by the last average. In this
way we get a function $T$ having the same averages as $W$,
namely,
\begin{equation}\label{eq:target}
 T(a,b)=\eta(a^2+1/2)(b^2+1/2)\geq\eta/4 .
\end{equation}
In particular, we have a positive lower bound even for $a=b=0$.
From \eqref{eq:W} and \eqref{eq:target}, we get
\begin{equation}\label{eq:difference}
 T-W=\eta(a^2-1/2)(b^2-1/2)+(4pq+2\eta)ab .
\end{equation}
Each term on the right is a product of a function of $s$ and a
function of $r$, both of mean zero. Taking a periodic primitive
of each factor in its own variable and using \eqref{eq:mixed}, we obtain $L(R)=T-W$.

\section{The phase functions and their periods}\label{sec:phases}

Let $E$ be a closed round disk in $\R^2$ and let $f$ and $t$ be
smooth on a neighborhood of $E$ with $t>0$ and $\det A(f)<0$.
We first choose a smooth orthonormal frame of principal directions
on a slightly larger open disk. In fact, the orthogonal projection
onto the positive eigenline of $A$ is $(A+\mu I)/G$. Thus the
positive eigenlines form a smooth line bundle. The unit vectors
of this bundle give a trivial double covering, since the disk is
simply connected. Take a smooth unit section and rotate it through
$\pi/2$ to obtain the second vector of the frame. We shall use
this change of basis to express $v_\pm$, $P_\pm$ and $C$ of
Section~\ref{sec:algebra} in the orthonormal frame of \eqref{eq:shape}.

\subsection{First integrals on a disk}
For our purpose we need a first integral in the strong sense,
i.e., a smooth function which is constant along each integral curve
of the given line field and whose differential vanishes nowhere.
We shall use the following result of Kamke \cite{Kam37} and Finn
\cite{Fin73} in the form given by Weiner \cite[p.~202]{Wei88}.

\begin{lemma}[{\cite[Corollary~1, p.~202]{Wei88}}]\label{lem:phase}
Let $\alpha$ be a smooth real one-form that is nowhere zero on a
neighborhood of a closed disk $E\subset\R^2$. On a possibly smaller
neighborhood of $E$, there exist smooth functions $\sigma$ and $\xi$
such that
\[
                  \diff\sigma=\xi\,\alpha,\qquad \xi>0 .
\]
\end{lemma}

\begin{proof}
Take an open disk $U$ containing $E$ such that $\overline U$ is
contained in the given neighborhood. Then $\ker\alpha$ is a smooth
line field on a neighborhood of $\overline U$. By the above
corollary with $r=\infty$, there exists a smooth first integral
$\sigma$ of $\ker\alpha$ on $U$ with $\diff\sigma\ne0$.
Since $\diff\sigma$ and $\alpha$ have the same kernel, one has
$\diff\sigma=\xi\,\alpha$, where
$\xi=\langle\diff\sigma,\alpha\rangle/|\alpha|^2$ with respect
to the Euclidean metric. Now $\xi$ vanishes nowhere and $U$ is
connected. Hence $\xi$ has constant sign on $U$. Replacing
$\sigma$ by $-\sigma$ if necessary, we get $\xi>0$.
\end{proof}

We identify a column vector $(c_1,c_2)^{\trans}$ with the one-form
$c_1\dd x_1+c_2\dd x_2$. By applying Lemma~\ref{lem:phase} to the
two nowhere vanishing one-forms $M^{-1}v_\pm$, we get smooth
functions $\sigma_\pm,d_\pm$ on a neighborhood of $E$ such that
\begin{equation}\label{eq:phase}
                  M D\sigma_\pm=d_\pm v_\pm,\qquad d_\pm>0 .
\end{equation}
We take $\sigma_+$ and $\sigma_-$ as the two phase functions.
We do not need the map $(\sigma_+,\sigma_-)$ to be one-to-one.
Note that a smooth line field on the whole plane need not admit
a first integral in the strong sense \cite[Theorem~1]{Wei88}.
In our case the two functions can be chosen separately on each disk.

\subsection{Choice of frequencies}
For any smooth function $Z=Z(x,s,r)$, set
\begin{equation}\label{eq:phasehessian}
 \Pcal Z=d_+^2 Z_{ss}P_+ + d_+d_- Z_{sr}C+d_-^2 Z_{rr}P_- .
\end{equation}
Here the derivatives with respect to $s$ and $r$ are taken with
$x$ fixed. To see how this expression occurs, set
$v(x)=N^{-2}Z(x,N\sigma_+(x),N\sigma_-(x))$.
In calculating $M(D^2v)M$, we get a factor $N$ each time we
differentiate one of the last two arguments. From \eqref{eq:phase},
the sum of the terms with two such factors is just $\Pcal Z$ at
$s=N\sigma_+(x)$ and $r=N\sigma_-(x)$. We shall give the full
calculation in Section~\ref{sec:step}.

From \eqref{eq:mixed}, one has
$L(\Pcal Z)=\ell d_+d_- Z_{sr}$. To prescribe the mixed term
we can divide by $d_+d_-$. Let us see what happens to the other
two terms. For instance, taking $Z=\sin s\sin r/(d_+d_-)$,
we get
\[
 d_+^2 Z_{ss}=-\frac{d_+}{d_-}\sin s\sin r,\qquad
 d_-^2 Z_{rr}=-\frac{d_-}{d_+}\sin s\sin r .
\]
Neither term contributes to $L(\Pcal Z)$. Both occur, however, in
the remainder in Taylor's formula, and we have no uniform upper
bound for either of the above ratios. We shall therefore take
frequencies comparable to $1/d_+$ in $s$ and to $1/d_-$ in $r$.

\subsection{Periodic functions depending on a positive parameter}
Let $\beta$ be a smooth function on $\R$ which is positive on
$(1/2,2)$ and vanishes elsewhere. For any $d>0$ and $k\in\Z$, set
\begin{equation}\label{eq:dyadic}
 b_k(d)=\frac{\beta(2^k d)}
              {\bigl(\sum_{j\in\Z}\beta(2^j d)^2\bigr)^{1/2}},
 \qquad a_d(s)=\sum_{k\in\Z} b_k(d)\cos(2^k s).
\end{equation}
For any $d>0$ some $2^k d$ belongs to $[1,2)$. Hence the
denominator is positive. Moreover,
$b_k(d)\ne0$ implies $1/2<2^k d<2$. So for a given $d$ there are
at most two nonzero coefficients. If there are two, their
indices are consecutive.

Let $I\subset(0,\infty)$ be a compact interval. There are only
finitely many indices $k$ for which $b_k(d)\ne0$ for some $d\in I$.
In particular, $a_d(s)$ is smooth in $(d,s)$. Denote by $k_0$
the least of these indices. Then $2\pi\,2^{-k_0}$ is a common
period of $a_d$ for all $d\in I$. By the orthogonality of the
cosines on this interval of integration and the choice of the
coefficients, one has
\[
             \langle a_d\rangle_s=0,\qquad
             \langle a_d^2\rangle_s
                   =\tfrac12\sum_k b_k(d)^2=\tfrac12 .
\]

Denote by $U_d,V_d,F_d$ the periodic functions of mean zero given by
\begin{equation}\label{eq:primitives}
 U_d'=a_d,\qquad V_d'=a_d^2-1/2,\qquad F_d'=U_d .
\end{equation}
The prime denotes differentiation in the phase variable. The
constant terms of $a_d$ and $a_d^2-1/2$ vanish. Integrating their
trigonometric expansions term by term and choosing the constants
of integration to give mean zero, we obtain $U_d$ and $V_d$.
Applying the same argument to $U_d$ gives $F_d$. These primitives
are independent of the choice of common period. For $d$ in a
compact subinterval of the positive real axis, only the
coefficients of a fixed finite sum vary. Hence the primitives
depend smoothly on the parameter.

The frequencies occurring in $a_d$ lie between $1/(2d)$ and $2/d$.
On squaring $a_d$ we have to consider the sums and differences
of these frequencies. Any sum is at most $4/d$. If two distinct
frequencies occur, the larger one is twice the smaller one. So
their difference is just the smaller one, which is at least
$1/(2d)$. It follows that the absolute value of any nonzero
frequency in $a_d$ or $a_d^2-1/2$ lies between $1/(2d)$ and $4/d$.
Both the number of terms and the coefficients are uniformly
bounded. By integrating and differentiating term by term we get
an absolute constant $C_0$ such that
\begin{equation}\label{eq:bounds}
 \begin{aligned}
  |a_d|+|U_d'|+|V_d'|&\leq C_0, &
  |U_d|+|V_d|+|F_d'|&\leq C_0 d,\\
  |F_d|&\leq C_0 d^2, &
  |U_d''|+|V_d''|&\leq C_0/d .
 \end{aligned}
\end{equation}
Note that in \eqref{eq:dyadic} we differentiate only the coefficients
when taking the derivative with respect to $d$. If we took
$\cos(s/d)$, differentiation with respect to $d$ would give the
unbounded factor $s/d^2$.

\subsection{The correction}
For any fixed $x$, take the coefficients of Section~\ref{sec:algebra}
at this point and set $a=a_{d_+}(s)$ and $b=a_{d_-}(r)$. In order
to get $T(a,b)$ as the coefficient of the second-order term, we set
\begin{equation}\label{eq:profiles}
 \begin{aligned}
  \Psi(x,s,r)&=\frac{F_{d_+}(s)}{d_+^2}+\frac{F_{d_-}(r)}{d_-^2},\\
  \Phi(x,s,r)&=\frac{\eta V_{d_+}(s)V_{d_-}(r)
             +(4pq+2\eta)U_{d_+}(s)U_{d_-}(r)}
                    {\ell d_+d_-}.
 \end{aligned}
\end{equation}
From \eqref{eq:primitives}, we have $F_d''=a_d$. Thus
\begin{equation}\label{eq:profilesid}
 \Pcal\Psi=S,\qquad R:=\Pcal\Phi,\qquad
 L(R)=\ell d_+d_- \Phi_{sr}=T-W,
\end{equation}
where the last equality follows from \eqref{eq:difference}.

We claim that on any compact subset of
$\{(\lambda,\mu,t):\lambda,\mu,t>0\}$, the operator norms of $S$
and $R$ are bounded independently of $s,r,d_+,d_-$. For $S$ this
follows immediately from \eqref{eq:S} and \eqref{eq:bounds}.
To estimate $R$, let $Y$ stand for either $U$ or $V$. Then we have
\begin{align*}
 \frac{d_+^2}{d_+d_-}|Y_{d_+}''(s)Y_{d_-}(r)|
 &\leq\frac{d_+}{d_-}\frac{C_0}{d_+}\,C_0d_-=C_0^2,\\
 |Y_{d_+}'(s)Y_{d_-}'(r)|&\leq C_0^2,\\
 \frac{d_-^2}{d_+d_-}|Y_{d_+}(s)Y_{d_-}''(r)|
 &\leq \frac{d_-}{d_+}\, C_0d_+\frac{C_0}{d_-}=C_0^2 .
\end{align*}
Since $\|P_\pm\|_{\op}=1$, $\|C\|_{\op}\leq2$ and $\ell$ has a
positive lower bound on the compact set, we get the required bound
for $R$ from \eqref{eq:phasehessian}. Here we need no bounds for
the derivatives with respect to $x$.

\section{Increasing the parameter on a disk}\label{sec:step}

To increase the parameter it suffices to perturb $f$ where
\eqref{eq:smallgap} gives a lower bound for $\lambda\mu$.
For a smooth function $v$ on a set $E$, write
\[
         \|v\|_{C^1(E)}=\sup_{x\in E}\bigl(|v(x)|+|Dv(x)|\bigr).
\]
Here and below, $\supp v$ denotes the closure of the set of points
where $v\ne0$. In applying the following proposition repeatedly,
we shall use the fact that $c(\tau)$ is independent of the minimum
of $B$ on the disk.

\begin{proposition}\label{prop:step}
For each $0<\tau\leq1$, there is a constant $c(\tau)>0$ with the
following property. Let $E\subset\R^2$ be a closed round disk, and
let $f$ and $t$ be smooth on a neighborhood of $E$. Suppose that on $E$
\begin{equation}\label{eq:assumptions}
 \det A(f)<0,\qquad G(A(f))<4,\qquad
 \tau\leq t\leq1,\qquad B(A(f),t)>0 .
\end{equation}
Let $\rho$ be a smooth function with $0\leq\rho\leq1$ and compact
support in the interior of $E$. Suppose that $h$ is smooth and satisfies
\begin{equation}\label{eq:increment}
                  0\leq h\leq c(\tau)\rho^2,\qquad t+h\leq1
\end{equation}
on $E$. Then for every $\gamma>0$, there is a smooth function
$\widetilde f$ such that the pair $(\widetilde f,t+h)$ satisfies
\eqref{eq:assumptions} on $E$ and
\[
 \supp(\widetilde f-f)\subset\supp\rho,\qquad
 \|\widetilde f-f\|_{C^1(E)}<\gamma .
\]
\end{proposition}

\begin{proof}
Set $A=A(f)$ and $G=G(A)$. By compactness, $\det A<0$ and $t>0$
on a neighborhood of $E$. We can thus choose the two phase
functions as in Section~\ref{sec:phases}. We shall first regard
$s$ and $r$ as independent variables.

\smallskip
\noindent\emph{Choice of the amplitude.}
Let $\theta\colon\R\to[0,1]$ be a smooth function which is zero on
$(-\infty,3/2]$ and one on $[7/4,\infty)$. Set
\begin{equation}\label{eq:u}
 u=\eps\rho\,\theta\left(\frac{4-G}{t}\right),
 \qquad 0<\eps\leq1 .
\end{equation}
By the choice of $\theta$, one has $G\leq4-3t/2$ on $\supp u$.
From \eqref{eq:smallgap} it follows that $(\lambda,\mu,t)$ belongs
to the compact set
\[
 \Kcal_\tau=\bigl\{(\lambda,\mu,t)\in[0,4]^2\times[\tau,1]:
          \lambda+\mu\leq4,\quad \lambda\mu\geq\tau^2/2\bigr\}.
\]
Since neither $\lambda$ nor $\mu$ exceeds $4$ on this set, we get
from $\lambda\mu\geq\tau^2/2$ that each is at least $\tau^2/8$.
In particular, for $p$ and $q$ given by \eqref{eq:directions},
one has
\[
              \eta_\tau=\min_{\Kcal_\tau}\frac{2tpq}{\lambda+\mu}>0.
\]

For any pair of phase values, consider the symmetric matrix
\begin{equation}\label{eq:model}
              A_*(x,s,r)=A(x)+u(x)S(x,s,r)+u(x)^2 R(x,s,r).
\end{equation}
On $\supp u$, by the estimates at the end of Section~\ref{sec:phases},
one has $\|A_*-A\|_{\op}\leq C_\tau u$ for some constant $C_\tau$
depending only on $\tau$. Outside $\supp u$ we have $A_*=A$.
Take $\eps$ sufficiently small so that $C_\tau\eps\leq\tau^2/16$.
Comparing the maxima and the minima of the quadratic forms of
$A$ and $A_*$ on the unit circle, we see that each eigenvalue of
$A_*$ differs from the corresponding eigenvalue of $A$ by at most
$\|A_*-A\|_{\op}$. Hence the two eigenvalues keep their signs
and we get
\begin{equation}\label{eq:gchange}
 |G(A_*)-G(A)|\leq\tau^2/8\leq t/8 .
\end{equation}
Thus $G(A_*)\leq 4-3t/2+t/8<4$ on $\supp u$, while
$G(A_*)=G(A)<4$ at the remaining points.

\smallskip
\noindent\emph{The increase of $B$.}
For any point of $\supp u$, the same estimate holds for the
change of each eigenvalue along the segment joining $A$ and $A_*$.
In particular, the matrices on this segment have norm at most $5$
and have two eigenvalues of opposite signs, both of absolute value
at least $\tau^2/16$. On the compact set of symmetric matrices
satisfying these bounds, $G$ is smooth and positive. So the
derivatives of $B$ with respect to the matrix entries up to order
three are bounded by a constant depending only on $\tau$.

Fix $t$ and expand $B(\cdot,t)$ at $A$. In the quadratic term
of Taylor's formula, any product containing $u^2R$ is of order
at least three in $u$. From \eqref{eq:W} and \eqref{eq:profilesid},
we get
\begin{align}
 B(A_*,t)
 &= B(A,t)+uL(S)+u^2\{L(R)+W(a,b)\}+O_\tau(u^3)\notag\\
 &= B(A,t)+u^2 T(a,b)+O_\tau(u^3).\label{eq:Taylor}
\end{align}
By the uniform bounds for the two matrices in the perturbation,
the absolute value of $O_\tau(u^3)$ is bounded by $C'_\tau u^3$,
where $C'_\tau$ depends only on $\tau$. In particular, $C'_\tau$
is independent of the choice of phase functions and of the
values of both phase variables. Decreasing $\eps$ if necessary, we may
assume that $C'_\tau\eps\leq\eta_\tau/8$. We now fix such an
$\eps$ depending only on $\tau$. By \eqref{eq:target}, we obtain
\begin{equation}\label{eq:gain}
 B(A_*,t)\geq B(A,t)+m_\tau u^2,\qquad m_\tau=\eta_\tau/8 .
\end{equation}
At a point where $u=0$ we have equality.

Set $c(\tau)=m_\tau\eps^2/4$. We claim that for any $h$ satisfying
\eqref{eq:increment}, one has
\begin{equation}\label{eq:preserve}
                   B(A_*,t+h)\geq B(A,t)
\end{equation}
on $E$ for any $s,r$. In fact, by \eqref{eq:B} we have
\[
 B(A_*,t+h)-B(A_*,t)=h\bigl(G(A_*)-4+2t\bigr)+h^2 .
\]
For $G(A)\geq4-7t/4$, it follows from \eqref{eq:largegap} and
\eqref{eq:gchange} that the coefficient of $h$ is bounded from
below by $t/4-t/8=t/8$. For $G(A)<4-7t/4$, the cutoff is equal
to one and hence $u=\eps\rho$. In this case we use the estimate
$B(A_*,t+h)-B(A_*,t)\geq-4h$. By \eqref{eq:increment}
we have
\[
                4h\leq m_\tau\eps^2\rho^2=m_\tau u^2 .
\]
Combining the above estimates with \eqref{eq:gain}, we get
\eqref{eq:preserve}.

\smallskip
\noindent\emph{Realization by a graph.}
We now use the functions in \eqref{eq:profiles} to approximate
$A_*$ in \eqref{eq:model} by the shape operator of a graph. Set
\begin{equation}\label{eq:actual}
 \begin{aligned}
 Z(x,s,r)&=u(x)\Psi(x,s,r)+u(x)^2\Phi(x,s,r),\\
 f_N(x)&=f(x)+N^{-2}Z\bigl(x,N\sigma_+(x),N\sigma_-(x)\bigr),
 \qquad N=1,2,\ldots .
 \end{aligned}
\end{equation}
We extend $f_N-f$ by zero outside $E$. This gives a smooth
function since $\supp u\subset\supp\rho\subset\Int E$.

For the given $f$, $t$ and $\rho$, the ranges of $d_\pm$ on
$E$ are contained in the interior of a compact subinterval of
$(0,\infty)$. By the construction in Section~\ref{sec:phases},
only finitely many frequencies occur on this interval. Hence we
can take a common period in each variable for all points of the
disk. Since differentiation with respect to the point of the disk
affects only the coefficients, $Z$ and its partial derivatives up
to order two are bounded on $E\times\R^2$. Here the bounds may
depend on the phase functions and on the other data of this step.

Write $(\sigma_1,\sigma_2)=(\sigma_+,\sigma_-)$. Denote by $Z_i$
and $Z_{ij}$ the first and second partial derivatives of $Z$ in
the phase variables. Here $D_x$ denotes differentiation in $x$
with the phases fixed. Evaluating the derivatives of $Z$ at the
arguments in \eqref{eq:actual}, we obtain by the chain rule
\begin{align*}
 D(f_N-f)&=N^{-2}D_x Z+N^{-1}\sum_{i=1}^2 Z_i D\sigma_i,\\
 D^2(f_N-f)
 &=\sum_{i,j=1}^2 Z_{ij}D\sigma_i D\sigma_j^{\trans}\\
 &\quad+\frac1N\sum_{i=1}^2
 \bigl(D_x Z_i D\sigma_i^{\trans}
       +D\sigma_i(D_x Z_i)^{\trans}+Z_i D^2\sigma_i\bigr)
       +\frac1{N^2}D_x^2 Z .
\end{align*}
It follows that $\|f_N-f\|_{C^1(E)}=O(N^{-1})$ and that
$D^2 f_N$ is bounded independently of $N$. By the smooth
dependence of $M$ on the gradient and the above $C^1$ estimate,
we have $M(Df_N)=M(Df)+O(N^{-1})$. From \eqref{eq:phase}, we
get $\Pcal Z$ by multiplying the first sum in the expression
for the Hessian on both sides by $M(Df)$. Thus by
\eqref{eq:profilesid} we have, uniformly on $E$,
\begin{equation}\label{eq:realization}
 \begin{aligned}
 A(f_N)&=A(f)+\Pcal Z+O(N^{-1})\\
       &=A_*\bigl(x,N\sigma_+(x),N\sigma_-(x)\bigr)+O(N^{-1}).
 \end{aligned}
\end{equation}

The functions $-\det A_*$, $4-G(A_*)$ and $B(A_*,t+h)$ are
strictly positive on $E\times\R^2$. By the choice of a common
period it suffices to consider a closed interval of one period
in each phase variable. Thus all three functions have positive
minima. For $B(A_*,t+h)$ we have, by \eqref{eq:preserve}, the
lower bound $\min_E B(A,t)>0$.

It follows from \eqref{eq:realization} that the three inequalities
still hold with $A(f_N)$ in place of $A_*$ for sufficiently
large $N$. Here $N$ may depend on the above minima, whereas
$c(\tau)$ depends only on $\tau$. Choose $N$ sufficiently large
so that in addition $\|f_N-f\|_{C^1(E)}<\gamma$. Then
$\widetilde f=f_N$ satisfies all the required conditions.
\end{proof}

\section{Construction of the entire graph}\label{sec:construction}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We start with the hyperbolic paraboloid and set
\[
 f_0(x)=x_1x_2,\qquad
 \kappa_0(x)=(1+|x|^2)^{-2},\qquad t_0(x)=\kappa_0(x)/8.
\]
For the function $f_0$, one has $Df_0=(x_2,x_1)^{\trans}$ and
$D^2f_0=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
From \eqref{eq:shape} and \eqref{eq:dettrace}, we get
\[
 \det A(f_0)=-\kappa_0,\qquad
 \|A(f_0)\|_{\op}\leq(1+|x|^2)^{-1/2}.
\]
Hence $G(A(f_0))\leq2$. Moreover, by the choice of the initial
parameter,
$B(A(f_0),t_0)\geq\kappa_0-4t_0=\kappa_0/2>0$.

For any positive integer $j$, set $E_j=\{x:|x|\leq j\}$. We shall
construct inductively a sequence of smooth pairs $(f_j,t_j)$ on
$\R^2$ satisfying \eqref{eq:open} such that $0<t_j\leq1$ on
$\R^2$ and $t_j=1$ on $E_j$.

Suppose that $(f_{j-1},t_{j-1})$ has been constructed.
Take a smooth radial function $0\leq\rho_j\leq1$ with support in
$\Int E_{j+1}$ such that $\rho_j=1$ for $j-1\leq|x|\leq j$.
For $j\geq3$, we take $\rho_j=0$ on a neighborhood of $E_{j-2}$.
Set $\tau_j=\min_{E_{j+1}}t_{j-1}>0$. For the constant given by
Proposition~\ref{prop:step}, take an integer $J_j\geq1$
such that $1/J_j\leq c(\tau_j)$. Set
\begin{equation}\label{eq:hj}
             h_j=\frac{\rho_j^2(1-t_{j-1})}{J_j}
\end{equation}
and use the same increment $h_j$ throughout the $j$-th stage.

In fact, we can apply Proposition~\ref{prop:step} successively
$J_j$ times on $E_{j+1}$ with $h=h_j$, $\rho=\rho_j$ and
$\gamma=\delta\,2^{-j-1}/J_j$. To see this, note that after
$i$ applications the parameter is
\[
 t_{j-1}+i h_j=
 \left(1-\frac{i}{J_j}\rho_j^2\right)t_{j-1}
             +\frac{i}{J_j}\rho_j^2,\qquad 0\leq i\leq J_j .
\]
It follows that the parameter belongs to $[\tau_j,1]$ on
$E_{j+1}$. Also $h_j\leq c(\tau_j)\rho_j^2$ by the choice of
$J_j$. At each application we choose the principal frame and the
two phase functions for the new data. The integer $J_j$ was
fixed before making any of these choices.

Denote the function so obtained by $f_j$. By adding the $C^1$
estimates and taking $i=J_j$ in the above equality, we get
\begin{equation}\label{eq:stage}
 \|f_j-f_{j-1}\|_{C^1(\R^2)}<\delta\,2^{-j-1},\qquad
 t_j=t_{j-1}+\rho_j^2(1-t_{j-1}) .
\end{equation}
Outside $\supp\rho_j$ one has $(f_j,t_j)=(f_{j-1},t_{j-1})$.
By \eqref{eq:stage}, $t_j=1$ for $j-1\leq|x|\leq j$ and wherever
$t_{j-1}=1$. Hence $t_j=1$ on $E_j$ by induction, the cutoff at
the first stage being one on the whole unit disk.

Fix $m\geq1$. For $j\geq m+3$ the cutoff vanishes on a
neighborhood of $E_{m+1}$. By the support condition in the
proposition, the pair is therefore unchanged on a neighborhood
of $E_m$ from that stage on. Since $m$ is arbitrary, we obtain
a smooth pair $(f,1)$ on $\R^2$ satisfying \eqref{eq:open}.
Indeed, on each compact set the second derivatives agree with
those of a single function obtained after finitely many steps.

Summing \eqref{eq:stage} gives
$\|f-f_0\|_{C^1(\R^2)}\leq\delta/2<\delta$.
For the curvature bounds we use the three strict inequalities
just obtained. The first gives the signs of the two principal
curvatures and the second gives the upper bound for their
difference. By the third inequality the product in \eqref{eq:B}
with $t=1$ is greater than four. The arithmetic--geometric mean
inequality now gives the lower bound in \eqref{eq:gap}.

The map $x\mapsto(x,f(x))$ is an embedding, the inverse being
the projection onto the first two coordinates. Let $(x_n,f(x_n))$
be a Cauchy sequence with respect to the distance induced by $g$.
Since $g$ dominates the Euclidean metric, $(x_n)$ converges to
some point $x$ of the plane. On a closed disk about $x$,
$g$ is bounded from above by a constant multiple of the Euclidean
metric. For sufficiently large $n$, we join $x_n$ to $x$ by the
line segment in this disk. By the upper bound for $g$, the length
of its lift to the graph tends to zero. Hence $(x_n,f(x_n))$ converges
to $(x,f(x))$ in the induced distance, so the graph is complete.

By \eqref{eq:dettrace}, one has $\det D^2f<0$. Thus
$Df\colon\R^2\to\R^2$ is a local diffeomorphism. Moreover, $Df$
is proper. In fact, by the above estimate for the gradient,
\begin{equation}\label{eq:proper}
                |Df(x)|\geq|Df_0(x)|-\delta=|x|-\delta .
\end{equation}
so the inverse image of any compact set is closed and bounded.
It follows that the image of $Df$ is both open and closed in
$\R^2$ and hence is the whole plane.

For completeness, we show that $Df$ is a covering map. For any
$y\in\R^2$, the fiber over $y$ is compact and discrete, hence
finite. Take mutually disjoint neighborhoods $U_1,\ldots,U_k$
of its points such that $Df$ maps each $U_i$ diffeomorphically
onto a neighborhood of $y$. For a sufficiently small ball $B$
about $y$, the inverse image of $B$ is contained in
$\bigcup_{i=1}^k U_i$. Otherwise we could take a sequence $x_j$
in the complement of this union such that $Df(x_j)\to y$.
By properness a subsequence would converge to a point $x$ in the
same complement with $Df(x)=y$, contrary to the choice of the $U_i$.
By shrinking $B$ we may assume that $B\subset Df(U_i)$ for any $i$.
So $B$ is evenly covered and $Df$ is a covering map. As the
plane is simply connected and the domain is connected, $Df$ is
a diffeomorphism.

Now $y\mapsto(-y,1)/\sqrt{1+|y|^2}$ is a diffeomorphism of
$\R^2$ onto the open upper unit hemisphere. Its composition
with $Df$ is just the Gauss map of $\Sigma_f$. To compute the
total absolute curvature of $\Sigma_f$, note that $\dd A=w\dd x$,
where $\dd x=\dd x_1\dd x_2$ is the Euclidean area element.
By making the change of variables $y=Df(x)$, we get
\begin{align*}
 \int_{\Sigma_f}|K|\dd A
 &=\int_{\R^2}\frac{|\det D^2 f(x)|}{(1+|Df(x)|^2)^{3/2}}\dd x\\
 &=\int_{\R^2}\frac{\dd y}{(1+|y|^2)^{3/2}}
   =2\pi\int_0^\infty\frac{s\dd s}{(1+s^2)^{3/2}}=2\pi .
\end{align*}
This completes the proof.
\end{proof}

\section{The principal curvatures at infinity}\label{sec:infinity}

In the theorem of Smyth and Xavier, the two infima in
\eqref{eq:separate} are taken over the whole surface. For the
graph constructed above, we shall see that the infima of $\lambda$
and $\mu$ over a disk of any fixed radius both tend to zero as
the center tends to infinity. In fact, to prove
\eqref{eq:localclaim}, we need only \eqref{eq:closeness},
\eqref{eq:gap} and the fact that $Df$ is a diffeomorphism.

Fix $r>0$ and set $U=B_r(z)$, $R=|z|$ and $y_z=Df_0(z)$.
As $Df_0$ is a linear isometry of $\R^2$, the estimate for the
gradient gives, for any $x\in\overline U$,
\begin{equation}\label{eq:disk}
             |y_z|=R,\qquad |Df(x)-y_z|\leq r+\delta .
\end{equation}
Hence $Df(U)\subset B_{r+\delta}(y_z)$. For $R>2(r+\delta)$
we have $|y|\geq R-r-\delta>R/2$ for $y\in Df(U)$.
Using \emph{planar} area and changing variables to $y=Df(x)$,
we obtain
\begin{equation}\label{eq:product}
 \begin{aligned}
 \int_U\lambda\mu\dd x
  &=\int_U\frac{|\det D^2 f|}{(1+|Df|^2)^2}\dd x
    =\int_{Df(U)}\frac{\dd y}{(1+|y|^2)^2}\\
  &\leq \frac{\pi(r+\delta)^2}{(1+(R-r-\delta)^2)^2}
    \leq \frac{16\pi(r+\delta)^2}{R^4}.
 \end{aligned}
\end{equation}

On the other hand, by the trace formula in \eqref{eq:dettrace},
we can write $\int_U(\lambda-\mu)\dd x$ as a boundary integral.
To estimate this integral we subtract from $Df/w$ the constant
vector $y_z/R$. From \eqref{eq:disk} we have $|w-R|\leq1+r+\delta$.
Thus
\[
 \left|\frac{Df}{w}-\frac{y_z}{R}\right|
 \leq\frac{|Df|}{w}\frac{|R-w|}{R}
      +\frac{|Df-y_z|}{R}
 \leq\frac{1+2(r+\delta)}{R}.
\]
Denote by $n$ the outward unit normal to $\partial U$ and by
$\dd s$ the arc length element. Since the flux of $y_z/R$ across
$\partial U$ is zero, by the divergence theorem we get
\begin{equation}\label{eq:flux}
 \left|\int_U(\lambda-\mu)\dd x\right|
 =\left|\int_{\partial U}\left(\frac{Df}{w}-\frac{y_z}{R}\right)
                       \cdot n\dd s\right|
 \leq \frac{2\pi r(1+2(r+\delta))}{R}.
\end{equation}

Take $R>\max\{2(r+\delta),2(1+2(r+\delta))/r\}$. Then the last
term in \eqref{eq:flux} is less than $\pi r^2$. Combining this
with $\int_U(\lambda+\mu)\dd x>2\pi r^2$, we obtain
\[
            \int_U\lambda\dd x\geq\frac{\pi r^2}{2},
 \qquad     \int_U\mu\dd x\geq\frac{\pi r^2}{2}.
\]
Since both factors of $\lambda\mu$ are positive on $U$, we have
\[
 \bigl(\inf_U\lambda\bigr)\int_U\mu\dd x\leq\int_U\lambda\mu\dd x,
 \qquad
 \bigl(\inf_U\mu\bigr)\int_U\lambda\dd x\leq\int_U\lambda\mu\dd x.
\]
By adding these two inequalities and using the above lower
bounds together with \eqref{eq:product}, we get \eqref{eq:localclaim}
with $C_{r,\delta}=64(r+\delta)^2/r^2$.

For $R$ sufficiently large, both infima are less than one.
Since the sum of the two functions is greater than two, there
is a point of the disk where $\lambda<1<\mu$ and another where
$\mu<1<\lambda$. So $H$ changes sign and vanishes at some point
of the segment joining these two points. At such a point we have
$K=-\lambda^2<-1$. In particular, $K$ does not tend to zero at
infinity, although $|K|$ is integrable on the whole surface.

Simon \cite[Theorem~(4.1)]{Sim77} proved that an entire graph in
$\R^3$ with quasiconformal Gauss map is a plane. For complete
multigraphs with bounded second fundamental form, the same
conclusion was obtained by Fern\'andez, G\'alvez and Mira
\cite[Theorem~A]{FGM23}. Here a multigraph is a surface which is
locally a graph over a fixed plane.

For a surface with $K<0$, the Gauss map $\nu$ is quasiconformal
in the sense of the above authors if and only if the ratio of
the larger to the smaller singular value of $\diff\nu$ is bounded
on the surface. Since $\diff\nu=-A$, the two singular values are
$\lambda$ and $\mu$. For our graph one has $|A|\leq\lambda+\mu<4$.
However, from \eqref{eq:gap} and \eqref{eq:localclaim} we see
that both $\lambda/\mu$ and $\mu/\lambda$ are unbounded outside
any compact set. Hence the Gauss map is not quasiconformal.

\medskip
\noindent\textbf{Acknowledgments.}
Xueyuan Wan was supported by the National Key R\&D Program of China (Grant No.~2024YFA1013200) and the National Natural Science Foundation of China (Grant No.~12671100). The author used ChatGPT as auxiliary tools in this work.
The author completed and verified all mathematical arguments and
takes full responsibility for the content of this paper.

\end{document}